\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.07in,top=1.02in,bottom=1.05in,headheight=15pt]{geometry}
\usepackage{graphicx}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype,booktabs,xcolor,fancyhdr,tikz,hyperref}
\definecolor{navy}{HTML}{133450}
\definecolor{pine}{HTML}{006A63}
\definecolor{clay}{HTML}{963B20}
\definecolor{graytext}{HTML}{465768}
\hypersetup{pdfauthor={Kunal Tyagi},colorlinks=true,linkcolor=navy,citecolor=pine,urlcolor=pine,
pdftitle={Learning a hidden cycle},
pdfsubject={Entropy of weighted paths and feedback for active learning}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\ind}{\mathbf 1}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\smallhead}[1]{\par\smallskip\noindent{\color{pine}\textbf{#1}}\enspace}
\newcommand{\R}{\mathbb R}

\newcommand{\op}{\mathrm{op}}
\newcommand{\eps}{\varepsilon}

\newcommand{\kl}{\mathrm{KL}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\Dih}{\mathcal D}
\begin{document}\thispagestyle{empty}
\begin{center}
{\color{navy}\LARGE\bfseries Learning a hidden cycle\par}
\vspace{.44em}
{\large The information needed to choose a useful experiment\par}
\vspace{.5em}
{\normalsize\bfseries Kunal Tyagi}\quad{\small\href{mailto:hello.jay.tyagi@gmail.com}{hello.jay.tyagi@gmail.com}}\par
\vspace{.25em}
{\small 1 January 2027}
\end{center}

\begin{abstract}
In a recurrent prediction problem, observations on all short sequences leave one sign completely undetermined. Yet they reveal how to measure that sign. The learner knows the length $k$ of an odd cycle. Its edge weights are projections of each input onto an unknown ordered orthonormal frame in $\R^d$. A query returns a noisy scalar trace. At polynomial acquisition cost, the feedback needed to choose the measurements is
\[
 \frac{kd-k(k+1)/2}{2}\,\log_2(k/\log k)+O(kd)
 \quad\text{bits}
\]
for $k\le d\le k^{O(1)}$. One message suffices. The converse allows any number of rounds and arbitrary training depths within budget. Its key step is a structural statement about a single informative sequence. An entropy identity for a weighted crossing of a path forces most of the hidden directions into a short list of approximate frames. With no feedback the logarithm of the optimal token cost is $k\log d+O(k)$. With unrestricted interaction we obtain $\Theta(d^2(k^2+\log(d/k)))$ tokens starting without a hint. For $B=k e^{\alpha k}$ at fixed positive $\alpha$ and $\log d=o(k)$, the log schedule range has order $kd\log(1/(1-e^{-\alpha}))$. We derive a six-input measurement that cancels first-order errors and test it against three equal-cost controls.
\end{abstract}

\section{A one-bit ambiguity with a large communication cost}

A laboratory collects responses to experiments and sends them to a learner. The learner can keep all the raw data but has a limited channel for telling the laboratory what to measure next. If a pilot has already reduced the problem to two hypotheses, how much must the learner send?

In the model studied here the pilot identifies the unknown coordinates and their cyclic order to high accuracy. It leaves a binary ambiguity. The experiment that resolves it is a sequence going around the cycle in the correct hidden directions. A laboratory ignorant of those directions faces a much harder search. Even allowing the laboratory to play much longer sequences to try many possibilities at once will not circumvent the communication cost.

This separation distinguishes three quantities. The target sign holds one bit. A second batch is sufficient. The number of bits needed to select that batch nevertheless grows as the dimension of a space of frames times a logarithmic factor. We determine it to within an additive constant per degree of freedom. The main difficulty in the converse is that an informative product can sum exponentially many small path weights without containing a single path of comparable weight.

\section{Measurements and main results}

Fix odd $k\ge5$, $d\ge k$, and an unknown real $d\times k$ frame $U$ with $U^\top U=I$. A token $x$ in the Euclidean unit ball of $\R^d$ gives a symmetric $k\times k$ matrix. Its only nonzero entries are on the edges of a cycle,
\[
 M_U(x)_{i,i+1}=M_U(x)_{i+1,i}=\langle u_i,x\rangle,\qquad i\in\mathbb Z/k\mathbb Z,
\]
where $u_i$ is column $i$ of $U$. A word $X=(x^1,\ldots,x^\ell)$ of any positive length costs $\ell$ tokens. The response is
\[
 f_U(X)+Z,\qquad f_U(X)=\tfrac12\tr \prod_{t=1}^\ell M_U(x^t),
 \qquad Z\sim N(0,1)
\]
with fresh independent noise. This is a tied linear recurrence on a matrix state starting at the identity. The learner knows $k,d$ and the cycle model. It sees no state, edge labels, directions or partition of the inputs. The prediction requirement is, for every $U$,
\begin{equation}\label{b:goal}
 \Pp_U\left(\sup_{|X|=k}|\widehat f(X)-f_U(X)|\le1/5\right)\ge .99 .
\end{equation}

\smallhead{Feedback.}
Fix all external random coins, excluding observation noise. The number of possible complete schedules, including lengths, inputs, timing choices that convey information and the stopping point, is at most $A$ as responses vary. The learner retains the entire transcript. The device choosing measurements gets only the feedback. This is a range bound on schedules, akin to randomized description length \cite{dwork}. Any protocol sending at most $b$ binary decisions in a protocol tree with no hidden channels has $A\le 2^b$. An arbitrary small range need not admit transmission online at that cost. Our attaining construction needs only a single index. A fixed design has $A=1$ for each seed. All token budgets are worst-case.

\begin{theorem}[Feedback cost]\label{b:main}
Let $p=kd-k(k+1)/2$, and let $A_*(B)$ be the least schedule range attaining \eqref{b:goal} with token budget $B$. For a sufficiently large absolute constant $C_0$, as $k$ grows with
\[
 B\ge C_0 k d^5\log(2k),\qquad \log B=o(k),
\]
one has, with natural logarithms,
\begin{equation}\label{b:inter}
 \log A_*(B)=\tfrac p2\log(k/\log B)+O(p).
\end{equation}
The lower bound allows adaptive queries of arbitrary lengths within the budget. The upper bound uses two batches with one message between them.
\end{theorem}

For polynomial $B,d$ in this regime, the answer is $(p/2)\log(k/\log k)$ up to $O(p)$. The converse holds for every fixed polynomial budget exponent, even below the sufficient pilot budget. This determines both the $\log k$ and $\log\log k$ contributions per free parameter. It does not determine the constant at scale $p$.

\begin{theorem}[No feedback and unrestricted feedback]\label{b:fixed}
There are absolute positive constants such that
\[
 c k(d/C)^k\le B_{\rm fixed}\le C'kd^k,\qquad
 B_{\rm adaptive}\le C''d^5\log(2k).
\]
Three batches suffice for the adaptive bound. If training is restricted to odd lengths, the exponential lower bound holds even with unrestricted feedback.
\end{theorem}

\smallhead{Two elementary facts.}
All the matrices are contractions, even on replacing amplitudes by absolute values, and have Frobenius norm at most $\sqrt 2$. Indeed for $\|v\|=1$, the absolute quadratic form is at most $2(\sum_i v_i^2v_{i+1}^2)^{1/2}\le1$. For the last inequality, maximize $\sum_{i\sim j}p_i p_j$ over probability vectors, counting edges once. Move mass from one of any two nonadjacent positive vertices to the other without decreasing the sum, possible by linearity. A maximizing support of minimum size is a clique of size at most two, giving $1/4$.

Every closed walk uses all edges with the same parity of multiplicity, by even degree at each vertex. At odd length every multiplicity is odd. Thus all short words of length below $k$ are insensitive to every sign, and all odd responses reverse under a single column flip. At length $k$, only complete laps remain,
\begin{equation}\label{b:lap}
 f_U(X)=\tfrac12\sum_{\pi\in\Dih_k}\prod_{t=1}^k\langle u_{\pi(t)},x^t\rangle ,
\end{equation}
where $\Dih_k$ denotes the $2k$ orders given by a start and direction. A lap using the true columns in order has value $1/2$.

\begin{lemma}[Prediction from aligned frames]\label{b:stab}
For two ordered orthonormal frames $V,U$ with $\rho=\|V-U\|_F$, their responses on length-$k$ words differ by at most $3\rho$ uniformly.
\end{lemma}
\begin{proof}
In \eqref{b:lap} hold the first two factors fixed in each term and compare the remaining tensor products. Their Frobenius distance is at most $\rho$, since each column occurs at most once and $1-\prod c_i\le\sum(1-c_i)$ for $c_i\in[-1,1]$. The sum of absolute products of the first two factors is at most two by Cauchy--Schwarz, since each column is used twice at each slot. This part costs at most $\rho$ after the factor $1/2$. Change each of the first two slots separately. The same Cauchy--Schwarz estimate with a difference matrix in one slot costs at most $\rho$ each.
\end{proof}

\section{Four inputs identify the lines and their order}\label{b:pilot}

A pair gives $x^\top UU^\top y$, independent of the frame when $d=k$. Four inputs can separate the lines. Write $a=U^\top x$, $b=U^\top y$ and count each neighboring pair once. Four-step closed walks bounce on one edge or use two neighbors twice each. Thus
\begin{align*}
 f(x,y,x,y)&=\sum_i a_i^2 b_i^2+2\sum_{i\sim j}a_i a_j b_i b_j,\\
 f(x,x,y,y)&=\sum_i a_i^2 b_i^2+\tfrac12\sum_{i\sim j}(a_i^2b_j^2+a_j^2b_i^2)
                  +\sum_{i\sim j}a_i a_j b_i b_j .
\end{align*}
With $N[i]=\{i-1,i,i+1\}$ this yields commuting matrices
\begin{equation}\label{b:slices}
 2f(x,x,y,y)-f(x,y,x,y)=y^\top B(x)y,\quad
 B(x)=\sum_i\left(\sum_{j\in N[i]}a_j^2\right)u_i u_i^\top .
\end{equation}
Polarization using $(e_a\pm e_b)/\sqrt2$ and coordinate tests recovers each entry from a constant number of scalar queries with bounded noise variance for a unit $x$. Use independent noises on different upper triangular entries and copy across the diagonal.

\begin{proposition}[Fixed pilot]\label{b:pilotclaim}
For $0<\delta$ below a numerical constant, one fixed batch of $O(d^5\log(2k)/\delta^2)$ tokens recovers all lines to maximum signed Euclidean error $O(\delta)$ in their cyclic order up to reversal and rotation, with probability at least $.995$. It uses randomized inputs independent of the responses.
\end{proposition}

\begin{proof}
Draw $L=\lceil C\log(2k)\rceil$ independent standard Gaussian vectors $g_s$ in $\R^d$. Abort to a fixed default on $\max_s\|g_s\|^2>C_1d$. Choose $C_1$ after $C$ so this has probability at most $.0005$ by Gaussian tails and $d\ge k$. For each accepted probe, normalize it, measure \eqref{b:slices} and rescale by $\|g_s\|^2$ to estimate $B_s=B(g_s)$. Use $C_2d^3/\delta^2$ repetitions per entry, rounding up. Each entry noise variance is at most $C_3 d^2$ divided by this count. For a unit vector the Gaussian quadratic form has variance at most twice this bound. A $1/4$-net of the unit sphere of size at most $9^d$, followed by a union bound, ensures all operator errors are at most $\delta$ with failure below $.0005$. Indeed the maximum absolute quadratic form on the net controls half the operator norm.

Let $H_s=I-\exp(-B_s)$. Its measured version has error at most $e^\delta\delta$ by the integral formula for differences of exponentials and $B_s\succeq0$. Along $u_i$ its eigenvalue is $h_{is}=1-\exp(-\lambda_{is})$, where
\[
       \lambda_{is}=\sum_{j\in N[i]}\langle g_s,u_j\rangle^2.
\]
Before the norm test, each $\lambda_{is}$ has law $\chi_3^2$. Two different profiles share $q=|N[i]\cap N[j]|\in\{0,1,2\}$ squared Gaussian terms, with the remaining terms independent. We use the following probability arguments for the original draws and union bound with the abort event.

For $c\in\{0,1\}^L$ put $H(c)=L^{-1}\sum_s c_s H_s$. The unknown code $c_s(i)=\ind_{\lambda_{is}\ge3}$ favors $i$ over every other eigendirection. Indeed for $i\ne j$ exchangeability gives
\[
 \E[c_s(i)(h_{is}-h_{js})]
 =\tfrac12\E[(c_s(i)-c_s(j))(h_{is}-h_{js})]>0.
\]
The integrand is nonnegative and strictly positive on an event of positive probability for each of the three overlap sizes. There is also a positive mean gap from the nullspace. Let $\gamma>0$ be half the smallest of these four means. Hoeffding's inequality and a union bound over at most $k^2$ comparisons ensure simultaneously a gap at least $\gamma$ for every $H(c(i))$, except with probability $.001$.

Enumerate all $2^L=k^{O(1)}$ codes. Retain the top unit eigenvector of each measured matrix whose measured gap exceeds $\gamma/2$. If $\delta$ is small enough, all the desired codes pass. Every retained one has a true gap at least $\gamma/4$. Its true top eigenspace is a single column line since the matrix is positive semidefinite and zero off the span. Projecting the noisy eigenvector equation onto the orthogonal complement bounds the sine of the angle by $O(\delta/\gamma)$. Clustering by absolute correlation greater than $1/2$ therefore gives exactly the $k$ lines to the stated accuracy. Use fixed tie breaking and a default if the count is incorrect.

It remains to order the representatives $v_i$, temporarily indexed by their true matches. Each $v_i^\top(I-\widehat H_s)v_i$ estimates $e^{-\lambda_{is}}$ within $O(\delta)$, uniformly. The pair-product expectation is
\[
 \E\exp(-\lambda_{is}-\lambda_{js})=5^{-q/2}3^{-(3-q)},
\]
by the Gaussian Laplace transform. The three values are different, and $q=2$ exactly for neighbors. Concentrate the true empirical products for every pair before choosing the representatives. Taking $C$ large and $\delta$ small makes both sampling and estimation errors together less than half the minimum separation with additional failure below $.001$. We can now read the order around the recovered cycle. No independence of the selected representatives from the measurements was assumed.
\end{proof}

\smallhead{Two routes to high precision.}
Taking $\delta=c/\sqrt k$ and projecting the ordered estimates onto a nearest orthonormal frame produces $V$ with $\|V-U'\|_F\le .01$, where $U'$ is the truth after reordering by a cycle symmetry and orienting the columns individually. Projection at most doubles the Frobenius error. This fixed pilot costs $O(kd^5\log(2k))$. Constants can make its failure probability strictly less than $.005$.

Alternatively begin at small fixed error $\zeta$ and use a second batch measuring every $B(v_i)$ on the unit estimates. At any true line $u_j$ its eigenvalue is at least $1-\zeta^2$ if $i\in N[j]$ and at most $\zeta^2$ otherwise. Since $N[i-1]\cap N[i+1]=\{i\}$, the sum $B(v_{i-1})+B(v_{i+1})$ isolates line $i$ with gap at least $1-3\zeta^2$. There is no Gaussian rescaling here. The earlier net argument needs $O(dk)$ repeats per entry for error $c/\sqrt k$ on every slice except with probability $.001$. The cost is $O(d^3k^2)$, giving the same $.01$ final frame tolerance.

\smallhead{Resolving the sign.}
By Lemma~\ref{b:stab} the lap of $V$ has response at least $.47$ for $U'$. For $U$ it differs by the product of the orientation signs. A constant number of repetitions recovers that sign with error below $.001$. Flip one estimated column if necessary. The remaining ambiguity leaves \eqref{b:lap} unchanged. This proves the three-batch assertion. For a fixed design, in parallel with the more accurate pilot measure each of the $d^k$ coordinate words a constant number of times. Contract their independent averages with $\bigotimes_i v_i$ after the pilot. Conditional on $V$, the result has the desired mean and variance equal to the reciprocal repeat count. This proves the fixed upper bound since $kd^5\log(2k)=O(kd^k)$ for $d\ge k\ge5$.

\section{What one informative word reveals}\label{b:cross}

For the converse in Theorem~\ref{b:main}, the relevant question is how many different frames can give appreciable response to the same word. A second moment bound alone will miss the feedback scale.

\begin{lemma}[List of frames]\label{b:list}
For any fixed odd word of length $\ell\le B$, $B\ge k$, there is a list of at most $2^k B^k(C\sqrt k)^{3k}$ real $d\times k$ matrices depending only on the word. If $|f_U(X)|\ge B^{-1}$, some matrix on the list is within $C'\sqrt{\log B}$ of $U$ in Frobenius norm. The centers need not be orthonormal.
\end{lemma}

\subsection{Extracting a path}

Put $\beta_{t,i}=|\langle u_i,x^t\rangle|$. Replacing the entries by their absolute values preserves contraction and bounds the absolute walk sum from above. Remove edge $(k-1,0)$ to leave a fixed path from $0$ to $k-1$. Every odd closed walk has nonzero winding, since its lift has displacement an odd multiple of $k$. A cyclic time shift exposes a segment crossing this path using only its edges. For positive winding, start at a visit to 0, lift from 0 and take the first hit of $k-1$ and last visit to 0 before that hit. Between these times the lift stays on the path. For negative winding use the reverse orientation.

There are at most $2\ell^2$ choices of marked starting slot, length and orientation. For a fixed choice, the complementary transfer between the endpoints is a matrix entry of a product of contractions and hence at most one. Marking a fixed slot and rotating is a bijection on indexed closed walks. The sum of absolute walk weights is at least $2/B$, so for some choice the total nonnegative path transfer $Z$ across the marked segment is at least $1/(B\ell^2)\ge B^{-3}$. Renumber the segment from $1$ to $n$ in time and the path from left to right.

\subsection{An entropy identity}

Draw a crossing $(V_0,\ldots,V_n)$ between the prescribed endpoints with probability proportional to its product of weights. Conditional on a vertex the remaining distribution is independent of the past. Write $\mu_t$ for its marginal at time $t$ and $\nu_t$ for the joint law of $(V_{t-1},V_t)$. The path is bipartite with a fixed start, so each edge at a given time has just one feasible direction. Equivalently $\nu_t$ is a law on edges. Let $b_t$ place weight $\beta_{t,i}^2$ on each path edge and all remaining probability on a dummy state, where $\nu_t$ vanishes. Define
\[
 D_t=\kl(\nu_t\Vert b_t),\qquad
 I_t=\kl(\nu_t\Vert\mu_{t-1}\otimes\mu_t),
\]
the first on edges and the second on ordered pairs of vertices. We have
\begin{equation}\label{b:entropy}
 \boxed{\displaystyle \sum_{t=1}^n(D_t+I_t)=-2\log Z\le6\log B .}
\end{equation}
Indeed the entropy of the path law is $\sum_t H(\nu_t)-\sum_{0<t<n}H(\mu_t)$ since the endpoints are fixed. It is also $\log Z-\sum_t\E\log\beta_{t,e_t}$, where $e_t$ is the traversed edge. Substituting into the definitions gives \eqref{b:entropy}.

Two consequences are useful. First the product law of successive marginals puts mass at most $I_t$ on nonedges. Restrict relative entropy to the adjacency event and use $-\log(1-z)\ge z$. Second, the squared Hellinger bound gives $\sum_a(\sqrt{\nu_t(a)}-\sqrt{b_t(a)})^2\le D_t$, including the dummy. The total error in these two conclusions grows at most logarithmically with the budget, even when the number of possible walks is exponential in the length.

\subsection{Most cuts are crossed in one concentrated step}

Fix $q=.01$. Call a step good if $D_t+I_t<q^2$, leaving $O(\log B)$ bad steps. For the cut between $i$ and $i+1$ write $r_t(i)$ for the mass strictly to its right at time $t$. It starts at zero and ends at one. Call the cut clean if some good step has $r_{t-1}(i)\le q$ and $r_t(i)\ge1-q$. At this step $\nu_t(i)\ge1-2q$, so no step serves two such cuts.

On a run of good steps, a change from right mass at most $q$ to at least $1-q$ forces a clean crossing. To see this, assign a bit to each time. When the possible current vertices have parity $i\bmod 2$, the bit is $\ind_{\{r_t(i)>q\}}$. On the other parity it is $\ind_{\{r_t(i)\ge1-q\}}$. A rise from zero to one in the first-to-second direction is exactly the desired crossing. In the reverse direction more than $q$ mass is on the left before the step and more than $q$ is on the right afterward. No left-to-right edge is available at that parity. Thus the product law would place more than $q^2$ on nonedges, a contradiction.

Let $\phi$ vanish on $[0,q]$, equal one on $[1-q,1]$ and interpolate linearly. At either endpoint of a good step the marginal puts at least $1-q^2$ mass on the neighbors of a single vertex. This follows by averaging the product-law adjacency probability over the other marginal. Those neighbors are at distance at most two. At most two cuts at this time have fractional $\phi(r_t(i))$.

Sum the net increases of $\phi(r_t(i))$ over cuts which never have a clean crossing. During a maximal good run at most four such cuts can increase, since an increase between integral values would force a clean crossing. On a bad step the total positive increase is at most $1/(1-2q)$ since $|r_t(i)-r_{t-1}(i)|\le\nu_t(i)$. Every cut gains one over the entire path. Thus the number missing a clean crossing is at most $4(1+\#\mathrm{bad})+\#\mathrm{bad}/(1-2q)=O(\log B)$. The use of net changes permits arbitrary backtracking.

\subsection{Inverting local mixing}

Let $G$ contain the clean edges and choose one witnessing time $t_i$ for each. Only $O(\log B)$ cycle edges are missing, including the removed edge. At a selected step $t=t_i$, Hellinger control implies $\beta_{t,i}\ge\sqrt{.98}-.01>.97$. Each endpoint marginal places at least $.98$ on the corresponding endpoint of $i$. Nonadjacency under the product law costs at most $I_t$, so each marginal has mass at most $I_t/.98$ outside the neighbors of the opposite endpoint. The only feasible edges between these neighborhoods belong to $\{i-1,i,i+1\}$. Hence $\nu_t$ puts mass at most $2I_t/.98$ outside these three. Apply the Hellinger bound to this outside set, including the dummy, to get
\[
 \left\|x^t-\sum_{j=i-1}^{i+1}\langle u_j,x^t\rangle u_j\right\|^2
 \le 2D_t+4I_t/.98.
\]
The dummy includes mass on the removed edge, the orthogonal complement and unused input norm. Allowing both cyclic neighbors at an endpoint can only improve the bound.

Form a matrix $X_G$ of the chosen physical tokens, one per retained edge in the original edge order. Keep the signed coefficients on the retained neighboring edges and the diagonal to obtain
\[
 X_G=U_G A+E,\qquad \|E\|_F^2=O(\log B).
\]
The selected times are distinct and each missing edge can cost at most two extra squared units from dropping its coefficients. The diagonal magnitudes exceed $.97$. Each off-diagonal magnitude is below $\sqrt{1-.97^2}<.244$, with at most two in any row or column. The off-diagonal operator norm is at most $.488$ by row and column sums. The least singular value of $A$ therefore exceeds $.48$.

Round these at most three coefficients per column to mesh $1/\sqrt k$ in $[-1,1]$, including endpoints. This changes the matrix by $O(1)$ in Frobenius norm and $O(k^{-1/2})$ in operator norm by sparsity. For large $k$ the rounded $\widetilde A$ has inverse norm at most three. Then
\[
 X_G\widetilde A^{-1}-U_G
   =[E+U_G(A-\widetilde A)]\widetilde A^{-1}
\]
has Frobenius norm $O(\sqrt{\log B})$. Complete the estimate by zeros on the missing edges, adding only $O(\log B)$ squared error. Enumerate subsets $G$, timestamps for retained edges and rounded coefficients, discarding ill-conditioned choices. The count is at most $2^k B^k(C\sqrt k)^{3k}$. Bounded $k$ can use a zero center with enlarged constant. This proves Lemma~\ref{b:list}.

\smallhead{Why taking one signed token per edge fails.}
Let $k=3m+1$ with $m$ even, $a=k^{-1/2}$. Split the first $k-1$ edges into triples. Traverse the outer edges of each triple using pure tokens, and between them insert three tokens with coefficients in the triple given by
\[
 (\sqrt a,\sqrt{1-a},0),\quad
 (\sqrt a,\sqrt{1-2a},\sqrt a),\quad
 (0,\sqrt{1-a},\sqrt a).
\]
Close with a pure token on the last edge. Between the prescribed endpoints the three possible central crossings have combined weight
\[
 z=2a\sqrt{1-a}+(1-a)\sqrt{1-2a}=1-a^2/2+O(a^3).
\]
The response is at least $z^m/2\to e^{-1/6}/2$. Yet the largest correlation available for each central direction is $\sqrt{1-a}$. Selecting the closest signed tokens incurs total squared error at least $2m(1-\sqrt{1-a})=\Theta(\sqrt k)$. Here the leakage is entirely local and a stable inverse is available.

\section{The exact leading cost of the message}\label{b:coding}

\subsection{Converse}

Let $U$ have the rotation-invariant distribution on orthonormal frames. For any fixed real center $W$,
\begin{equation}\label{b:ball}
 \Pp(\|U-W\|_F\le t)\le(Ct/\sqrt k)^p .
\end{equation}
Indeed, expose columns in order. In residual dimension $m=d-j+1$ at step $j$, the new column is uniform on a unit sphere. A ball of radius $x$ about any fixed ambient center intersects this sphere in probability at most $(Cx)^{m-1}$. For $x<1/4$, enclose the intersection in a cap of chordal radius $2x$ about a point in it and project onto its tangent plane, with bounded area distortion. For $m=1$ or larger radii the trivial bound suffices. Integrating the cap estimate against $e^{-y}$ with $x=\sqrt{y/s}$ gives a conditional Laplace bound $(C\sqrt{m/s})^{m-1}$ on the squared distance at parameter $s>0$ by the gamma integral. The exponents $m-1$ sum to $p$. Iteration followed by Markov's inequality gives $e^{st^2}(C\sqrt{d/s})^p$. Take $s=p/(2t^2)$ and use $p\ge .4kd$.

Since $\log B=o(k)$, the log of the list size in Lemma~\ref{b:list} is $O(k\log B+k\log k)=o(p)$. For each fixed odd word we now have
\begin{equation}\label{b:tail}
 \Pp_U(|f_U(X)|\ge B^{-1})
 \le \exp\left\{-\tfrac p2\log(k/\log B)+O(p)\right\}.
\end{equation}
Fix a seed. Across the entire menu there are at most $AB$ words, even when the schedule eventually used depends on the teacher. Take a union bound over this fixed collection.

Compare the laws of a reference frame, seed and transcript when the teacher is the reference or has its first column negated. Off the exceptional union every available odd mean is smaller than $B^{-1}$ in magnitude, and every even mean agrees. Conditional on the seed and reference, the chain rule for Gaussian shifts gives divergence at most $2B/B^2$ even for adaptive designs. Pad stopped paths identically. Conditional total variation is at most $B^{-1/2}$ on this event and at most one elsewhere.

After acquisition give the reference to a tester. The prediction at the reference lap distinguishes $1/2$ from $-1/2$ with error at most $.01$ by \eqref{b:goal}. Thus joint total variation is at least $.98$. Averaging the conditional bounds forces $AB$ times the right side of \eqref{b:tail} to be at least $.98-B^{-1/2}$. Taking logs proves the converse in Theorem~\ref{b:main}.

\subsection{One message suffices}

We use an operator norm net for frames. A direct construction keeps the constants uniform in the aspect ratio. Let $E$ be the first $k$ coordinate columns. Every frame $V$ admits a representation
\[
 V=\exp\begin{pmatrix}0&-T^\top\\T&0\end{pmatrix} E\exp(S)J ,
\]
where $T$ has size $(d-k)\times k$ and operator norm at most $\pi/2$, $S$ is skew-symmetric of size $k$ with norm at most $\pi$, and $J$ is the identity or reflection of the first coordinate. To see this take $E^\top V=L\diag(\cos\theta_i)R^\top$ by singular value decomposition. The lower components of $VR$ are orthogonal with lengths $\sin\theta_i$. For each positive angle denote its normalized lower component by $w_i$. Then $T=\sum_{\theta_i>0}\theta_i w_i L_i^\top$ rotates each corresponding column $L_i$ of $L$ into the required plane under the block exponential. The remaining right factor $LR^\top$ is $\exp(S)J$ by the real rotation-block form of a determinant-one orthogonal matrix after a possible reflection.

The difference of exponentials of skew matrices is bounded in operator norm by the difference of their arguments, by the integral formula. Radius-$\eps/2$ nets of the two coordinate balls thus give an $\eps$-net of frames. A disjoint small-ball volume comparison in each normed space gives cardinality at most $2(C/\eps)^p$, since $(d-k)k+k(k-1)/2=p$. For $d=k$ omit the empty coordinate block.

Run the fixed high-precision pilot of Section~\ref{b:pilot} and send the index of a net frame $W$ within operator distance
\[
                   \eps=\tfrac14\sqrt{\log B/k}
\]
of the fitted frame $V$. Use a fixed default on detected failure. On pilot success the maximum column error from $U'$ is at most $\eps+.01$, and
\[
 \|W-U'\|_F^2\le(.01+\sqrt{\log B}/4)^2\le(\log B)/10
\]
eventually. Each diagonal correlation is positive. Using $\log(1-z)\ge-2z$ for $0\le z\le1/2$, the aligned product is at least $B^{-1/10}$. Every other dihedral order moves at least $k-1$ positions and its product has magnitude at most $(\eps+.01)^{k-1}$. Their sum is negligible because $\log B=o(k)$. The selected lap for $U'$ thus has mean at least $B^{-1/10}/4$.

The device repeats this lap $O(B^{1/5})$ times. Gaussian testing recovers the sign except with probability $.001$, at cost $O(k B^{1/5})=o(B)$. The constant in the budget assumption leaves enough room after the pilot. Correct the parity of the \emph{unquantized} pilot estimate and apply Lemma~\ref{b:stab}. The rounded frame only chooses the experiment. Taking logs of the net size proves the upper bound. This argument prices communication and observations, allowing unbounded local computation.

\section{No feedback even at arbitrary depth}\label{b:moment}

The list estimate treated responses detectable with subexponential budgets. To price fixed schedules on an exponential scale we need a different argument. We prove that for every fixed odd word, without any length restriction,
\begin{equation}\label{b:momentbound}
                \E_U |f_U(X)|^2\le (C/d)^k.
\end{equation}
Here $U$ is a uniform random orthonormal frame. Expanding all walks separately would introduce a factor exponential in the length. We group walks by the order in which they discover edges and charge all possible discovery times to the contraction of the partial walk.

\subsection{Discovering one more edge}

Use absolute amplitudes $\beta_i(t)=|\langle u_i,x^t\rangle|$. Fix the starting vertex and the order $e_1,\ldots,e_{k-1}$ of the first $k-1$ distinct edges reached. The visited edges grow as an interval, so there are at most $k2^{k-1}$ possibilities including the start. For $0\le j\le k-2$, let $v_j(t)$ be the vector of walk weights on vertices at time $t$ with exactly the first $j$ discoveries in that order. At $j=k-1$ allow unrestricted continuation. Initially only the starting coordinate at stage zero is one. Stage zero vanishes after one step. At subsequent stages,
\[
 v_j(t)=A_j(t)v_j(t-1)+
         \beta_{e_j}(t)p_j\langle b_j,v_{j-1}(t-1)\rangle .
\]
Here $b_j,p_j$ are basis vectors at the old boundary and new vertex, respectively. The matrix $A_j(t)$ uses the first $j$ edges up to $k-2$, then the full cycle at the last stage. Let $E_j$ be its edge set and $q_j(t)=1-\sum_{i\in E_j}\beta_i(t)^2$, with $q_0(t)=1$. Then
\[
 0\le q_j(t)\le q_{j-1}(t),\qquad
 \|A_j(t)\|_{\op}\le\sqrt{1-q_j(t)},\qquad
 \|A_j(t)p_j\|\le\sqrt{q_{j-1}(t)} .
\]
The last inequality holds because no edge at the new vertex was previously present. This is the reason to stop at $k-1$ discoveries.

Partition time separately at each stage by cutting a bin whenever its sum of $q_j$ first reaches one. Each completed bin has mass between one and two. Write
\[
 m_j=\sum_{\text{stage }j\text{ bins }D}
       \max_{t\in D}\max\{\|v_j(t-1)\|,\|v_j(t)\|\},\qquad m_0=1.
\]
For a stage $j-1$ bin $F$ denote its summand by $S_F$ and put $a_F=\sum_{t\in F}\beta_{e_j}(t)^2$. Decompose $v_j$ linearly into responses driven by the forcing from each such bin. For the response driven only on $F$, initially zero, let $M$ be its maximum norm in $F$. Square the recursion and sum the increments to that maximum, dropping negative terms. By symmetry of $A_j$ the cross term uses the bound on $A_jp_j$, giving
\[
 M^2\le S_F^2 a_F+
      2MS_F\sum_{t\in F}\beta_{e_j}(t)\sqrt{q_{j-1}(t)}
 \le S_F^2 a_F+2\sqrt{2a_F}\,MS_F.
\]
Consequently $M\le(\sqrt2+\sqrt3)S_F\sqrt{a_F}$. That parent bin meets at most four child bins since their mass in it totals at most two. Subsequent complete unforced child bins shrink the amplitude by at least the factor $e^{-1/2}$, using $\sqrt{1-q}\le e^{-q/2}$. Including a possible partial final bin and summing maxima gives
\[
                         m_j\le23\sum_F S_F\sqrt{a_F}.
\]

\subsection{Averaging the discoveries}

Condition on the first $j-1$ frame directions in discovery order. The parent bins and $S_F$ are fixed. The next direction is uniform on the residual sphere. Thus
\[
 \E[a_F\mid\text{previous directions}]
 =\frac{\sum_{t\in F}\big(\|x^t\|^2-\sum_{i\in E_{j-1}}\beta_i(t)^2\big)}
             {d-j+1}\le\frac2{d-j+1}.
\]
The deterministic bound at the last stage is uniform in the remaining unlisted direction. By conditional Minkowski,
\[
 \E[m_j^2\mid\text{previous directions}]
 \le\frac{2\cdot23^2}{d-j+1}m_{j-1}^2.
\]
Every odd closed walk reaches this final stage. Additional open walks only enlarge the bound. Taking Minkowski over starting vertices and orders yields
\[
 \E|f_U(X)|^2
 \le \tfrac14(k2^{k-1})^2
 \frac{(2\cdot23^2)^{k-1}}{d(d-1)\cdots(d-k+2)}.
\]
For $d\le k^2$ this proves \eqref{b:momentbound}, since the falling product is at least $(d/e)^{k-1}$ by averaging logarithms of the largest $k-1$ integers up to $d$, and $d\le k^2$ is absorbed in an absolute constant to the power $k$.

For $d>k^2$ and $\ell<2k$ expand over at most $k2^{2k}$ walks. Retain just one factor per edge in each squared weight. These chosen slots are fixed for a fixed walk. Successive conditioning bounds the expected squared weight by $1/[d(d-1)\cdots(d-k+1)]$. Minkowski gives the result. For $\ell\ge2k$ bound the trace magnitude by $k$ times the product of the first $2k$ operator norms. Each is at most $2\max_i|\langle u_i,x\rangle|$ by row sums. The spherical coordinate moment is
\[
 \E\|M_U(x)\|_{\op}^{4k}
 \le k2^{4k}\frac{1\cdot3\cdots(4k-1)}{d(d+2)\cdots(d+4k-2)}
 \le k2^{4k}(4k/d)^{2k}.
\]
This follows by separating radius and direction in a standard Gaussian. H\"older over $2k$ slots now gives $\E|f|^2\le(k/2)^2 k2^{4k}(4k/d)^{2k}\le(C/d)^k$ since $d>k^2$. This completes \eqref{b:momentbound}.

\smallhead{Statistical consequences.}
Under the final-sign comparison used in Section~\ref{b:coding}, a fixed schedule gives joint divergence at most $2(B/k)(C/d)^k$ by \eqref{b:momentbound}. Only words of length at least $k$ can distinguish the hypotheses. Total variation must reach $.98$, so Pinsker proves the fixed lower bound. For adaptive odd-only training, include a uniform hidden flip in a comparison with a pure-noise transcript. Under pure noise all schedules are independent of the frame. The reverse divergence to the true joint law is at most $(B/2k)(C/d)^k$. A tester supplied with the reference frame identifies the hidden flip with probability $1/2$ under pure noise versus at least $.99$ in the true law. This proves the last assertion of Theorem~\ref{b:fixed}.

\section{Refinement from approximate directions}\label{b:refine}

The pilot cost need not reflect the cost of improving a rough solution. Suppose ordered unit vectors $v_i$ are supplied, each within $1/200$ of the corresponding true line after independent sign choices and a single cycle symmetry. The learner must handle every such teacher and set of supplied vectors.

\begin{theorem}[Local cost]\label{b:local}
For sufficiently large odd $k$ and all $d\ge k$, the additional minimax token cost of \eqref{b:goal} with these coarse estimates is $\Theta(k^2d^2)$. The upper bound takes $O(\log\log k)$ batches. The lower bound allows arbitrary lengths and unlimited interaction and also holds without the coarse estimates.
\end{theorem}

\subsection{A six-token experiment that cancels first-order errors}

Write $u'_i$ for the orientation of the true line toward $v_i$. Define a vector $g_i$ by
\begin{equation}\label{b:six}
 \langle x,g_i\rangle=2f_U(x,v_{i-1},v_{i-1},v_i,v_{i+1},v_{i+1}).
\end{equation}
At the true directions $g_i=u'_i$. Indeed the square of the elementary edge matrix is the projector onto its endpoints. The two neighboring projectors on opposite sides of edge $i$ leave a single directed entry. Even words are insensitive to sign changes.

Write $v_j=c_j u'_j+e_j$ with $e_j\perp u'_j$. Every term with exactly one error vanishes. Replacing the central occurrence by a different edge requires $x$ to use that same edge, by even multiplicity. Only edge $i$ connects the neighboring projector supports. Replacing one of the two left neighbors requires the new edge to be $i$ and $x$ to use $i-1$, by parity and orthogonality. But $x$ is cyclically adjacent to the untouched last edge $i+1$, which is disjoint from $i-1$. The other side is identical by reversal.

For maximum line error $\varepsilon$, telescope the five positions from $c_j u'_j$ to $v_j$. In each difference subtract the vanishing single-error term and telescope the earlier positions once more. Each of the ten resulting terms has two errors. Contraction and the Frobenius bounds at two slots give absolute trace at most $2\varepsilon^2$ per term for unit $x$. The scalar $c_{i-1}^2c_ic_{i+1}^2$ differs from one by at most $5\varepsilon^2/2$. Therefore
\[
                        \|g_i-u'_i\|\le23\varepsilon^2.
\]

For each of the $d$ coordinate inputs, double the sample mean of the noisy half-trace to estimate the corresponding coordinate in \eqref{b:six}. Normalize the resulting vector. Let $\varepsilon_0=1/200$ and iterate $\varepsilon_{j+1}=\max\{.01/\sqrt k,100\varepsilon_j^2\}$ until the first target tolerance is reached. At iteration $j$ use $\lceil Cd/\varepsilon_{j+1}^2\rceil$ repeats per coordinate. The independent Gaussian coordinate noises then have variance at most $4\varepsilon_{j+1}^2/(Cd)$. Gaussian norm concentration and $d\ge k$ make every vector noise norm at most $\varepsilon_{j+1}/4$ with joint failure below $.002$ over all $O(k\log\log k)$ updates. Normalization at most doubles distance to a unit vector. Thus each error is at most $46\varepsilon_j^2+\varepsilon_{j+1}/2<\varepsilon_{j+1}$.

Before the final capped step the tolerances decrease at least geometrically, so $6kd$ times the sum of repeat counts is $O(k^2d^2)$. Project to a nearest frame, resulting in Frobenius error at most $.02$. The final lap sign experiment and Lemma~\ref{b:stab} prove the upper bound.

\subsection{A derivative bound independent of the width}

We next explain why choosing very long words cannot improve the local rate. For any differentiable frame path and word of length $\ell$,
\begin{equation}\label{b:grad}
 \left|\frac{\mathrm d}{\mathrm dt}f_{U(t)}(X)\right|
       \le C\sqrt{\ell}\,\|\dot U\|_F .
\end{equation}
Normalize $\|\dot U\|_F=1$. At a single input let $M=M_U(x)$ and $D=\dot M_U(x)$. Both have operator norm at most one and Frobenius norm at most $\sqrt2$. We claim for unit $v,w$,
\begin{equation}\label{b:loss}
 |w^\top Dv|\le C\left(\sqrt{1-\|Mv\|^2}+\sqrt{1-\|Mw\|^2}\right).
\end{equation}
Put $\delta=1-\|M\|_{\op}^2$. Only small $\delta$ needs proof. Negate $M,D$ together if necessary so the largest eigenvalue is $\lambda=\|M\|_{\op}$. Triangle-freeness gives $\tr M^3=0$. For the most negative eigenvalue $-\mu$, we have $\lambda^3\le\mu(2-\lambda^2)$ by bounding the sum of absolute negative cubes. Thus $\mu\ge1-O(\delta)$. With corresponding unit eigenvectors $a,b$,
\[
 M=\lambda aa^\top-\mu bb^\top+F,\quad Fa=Fb=0,\qquad
 \|F\|_F^2\le2-\lambda^2-\mu^2=O(\delta).
\]
The diagonal of $M$ vanishes, giving $\sum_i(a_i^2-b_i^2)^2=O(\delta)$. On graph edges $M^2$ vanishes. Using $\|F^2\|_F\le\|F\|_F^2$ gives $\sum_{i\sim j}(a_i a_j+b_i b_j)^2=O(\delta^2)$. The identity
\[
 (a_i b_j+a_j b_i)^2=(a_i a_j+b_i b_j)^2-
 (a_i^2-b_i^2)(a_j^2-b_j^2)
\]
and degree two imply the sum of the left sides over edges is $O(\delta)$. Since the derivative edge coefficients have Euclidean norm at most one, $|a^\top D b|=O(\sqrt\delta)$.

For either $z=a,b$ put $h_i=2z_i z_{i+1}$, so $\|h\|\le1$. Since $|\langle Uh,x\rangle|=|z^\top Mz|\ge1-O(\delta)$, the input lies within $O(\sqrt\delta)$ of $\pm Uh$. Differentiating orthonormality gives $\langle Uh,\dot U h\rangle=0$, hence $|z^\top Dz|=O(\sqrt\delta)$. Thus the entire compression of $D$ to the two-dimensional plane is $O(\sqrt\delta)$. Each unit vector has norm outside this plane bounded by a constant times its own square root deficit from \eqref{b:loss}, since $\|F\|_{\op}^2=O(\delta)$. Both squared-norm deficits are at least $\delta$. This proves \eqref{b:loss}.

Differentiate an arbitrary scalar matrix element of a product with unit endpoints. At slot $j$ apply \eqref{b:loss} by homogeneity to the incoming forward and backward vectors. For a vector $v_j$ the term is bounded by $C\sqrt{\|v_j\|^2-\|M_jv_j\|^2}$, plus the corresponding backward term, since both incoming norms are at most one. The two sums of squared deficits telescope separately to at most one. Cauchy--Schwarz bounds the operator norm of the differentiated product by $2C\sqrt\ell$. To pass to the trace, leave the two end factors out, use their Frobenius bounds and apply the operator bound to the interior. Differentiating either end contributes at most one after the half-trace. Length one has trace zero. This proves \eqref{b:grad}.

\subsection{A lower bound on the remaining precision cost}

Set $s=\lfloor k/2\rfloor$, $m=s(d-s)\asymp kd$. For $A\in\R^{(d-s)\times s}$ take the frame
\[
 U(A)=\exp K(A)\,E,\qquad K(A)=
 \begin{pmatrix}0&-A^\top\\ A&0\end{pmatrix}.
\]
The orthogonal exponential integral makes this map $\sqrt2$-Lipschitz in Frobenius norm. Equation~\eqref{b:grad} bounds the squared parameter-gradient norm of any response by $C\ell$.

Use independent prior densities $h^{-1}\cos^2(\pi t/(2h))$ on $[-h,h]$ for the entries of $A$, with $h=30/\sqrt m$. With probability $1-o(1)$ uniformly in $d\ge k$, $\|A\|_{\op}\le a=1/400$. Indeed each fixed unit bilinear form has tail at threshold $a/2$ bounded by $2\exp(-ca^2/h^2)$ by bounded independence. Two $1/4$-nets cost at most $9^d$, absorbed as $m/d\to\infty$. On this good set each column is within $a$ of its coordinate vector. Supply the same $E$ as coarse estimate throughout, truncating at the worst-case budget $B$ even for atypical parameters.

For good $A,A'$ one has $\|A-A'\|_F\le2\|U(A)-U(A')\|_F$. Indeed the first $s$ columns of the linear difference have norm $\|A-A'\|_F$, and higher terms cost at most $\sqrt2(e^a-1)\|A-A'\|_F$ by telescoping powers. Select from a finite net of the good set in the prior cube the frame with highest predicted value on its own lap. By compactness a fine enough net has a candidate with true value at least $.499$. On uniform success the selected lap thus has true value at least $.099$. The off-diagonal correlations between good frames are at most $2a$, so \eqref{b:lap} bounds the identity product below by $.198-(2k-1)(2a)^{k-1}\ge.19$. Taking logs gives squared frame distance at most $-2\log(.19)$, hence squared parameter error below 14. Even on failure, the squared diameter of the cube is 3,600. The expected squared error is at most $50+o(1)$.

The conditional score of each Gaussian measurement is its centered noise times its parameter gradient for the fixed history. The scores have zero conditional mean. Summing conditional variances gives likelihood Fisher trace at most $CB$, after padding stopped transcripts with independent noise. The prior Fisher trace is $\pi^2m^2/900$. Integrating by parts against the joint density, which vanishes at the prior boundary, gives expected inner product $m$ between the estimation error and the joint score. Cauchy--Schwarz bounds the risk below by
\[
                  \frac{m^2}{CB+\pi^2m^2/900}.
\]
For sufficiently small $B/m^2$ this exceeds $50+o(1)$, proving Theorem~\ref{b:local}. The argument is asymptotic. It does not give practical constants at the small sizes tested next.

\section{Learning from simulated noisy traces}\label{b:tests}

The proofs use a search over binary combinations of slices to get uniform theoretical control. In simulations we used full arrays of coordinate measurements and approximate joint diagonalization. The full arrays have high acquisition costs. They let us compare optimizers on exactly the same observations and evaluate a separate experimental question about \eqref{b:six}.

\smallhead{Pilot study.}
We drew 12 independent Haar teachers at each $k=5,7,9,11,13$, with $d=k+2$. We measured every ordered coordinate pair $8k^2$ times and every ordered quartet either $\lceil k^2/4\rceil$ or $8k^2$ times. Independent Gaussian means were drawn before any symmetry pooling. All methods had 101 length-$k$ probes after the pilot. Adaptive methods used the lap of the fitted frame. Fixed controls repeated a preselected Haar lap or used 101 preselected independent Haar laps. They kept the same short-data fit as the ordered-slice method with gradient refinement.

For the structural method we fit the span on pairs, use Jacobi rotations on the quartet slices, and construct the cycle via nearest-neighbor search and two-edge improvements. An alternative uses raw symmetrized pairings without ordering subtraction. The gradient fit uses a Cayley parameterization and weighted Gaussian least squares. The four-start control optimizes from random rotations of the estimated span, with up to 80 iterations per start. Its stronger variant reorders the best fit and optimizes for up to 50 more iterations. We charge for measurements, without equating optimization time.

\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Pilot and probe & Order hits & Relative error at $k$ & RMSE at $3k$\\
\midrule
Ordered slices & $30/60$ & $1.286/.195$ & $.249/.0157$\\
Ordered slices with gradient & $45/60$ & $.837/.128$ & $.161/.0072$\\
Raw slices with gradient & $57/60$ & $.695/.128$ & $.139/.0072$\\
Four-start gradient & $24/27$ & $1.131/.840$ & $.212/.1450$\\
Gradient, reorder, refine & $49/60$ & $.792/.128$ & $.154/.0072$\\
Fixed repeated lap & $45/60$ & $1.318/1.311$ & $.260/.3232$\\
Fixed list & $45/60$ & $1.330/1.125$ & $.265/.2735$\\
\bottomrule
\end{tabular}

\smallskip
\parbox{.96\linewidth}{\footnotesize\color{graytext}Each pair gives low then high measurement budget, each over the same 60 teachers. Order hits are counts out of 60 in each regime. Relative error is the Frobenius error of the signed response tensor divided by its true norm. The right column is an absolute-scale average of per-teacher root mean squared errors.}
\end{center}

We compute the relative tensor error exactly from \eqref{b:lap}. Its square is $2-2\sum_{\pi\in\Dih_k}\prod_i (V^\top U)_{i,\pi(i)}$ by orthogonality. For $3k$ we test on 16 walks with random start and orientation, unit inputs at angle $.8/\sqrt{3k}$ to the true signed directions, and 16 shuffled controls. These teacher-dependent diagnostics are withheld from training. At high pilot budget the stronger gradient control matched both refined slice methods at the displayed precision. Discrete ordering accounts for an important part of the improvement.

\smallhead{Fresh follow-up.}
We tested \eqref{b:six} on 24 new teachers at each of three sizes. The common pilot used $8k^2$ repeats per pair, $\lceil k^2/2\rceil$ per quartet, raw symmetrized slices, ordering and gradient fitting. It recovered the order in all 72 cases. We applied a single six-token update and projected the resulting matrix jointly to the nearest frame. The one-sided control used $(e_a,v_i,v_{i-1},v_{i-1},v_{i-1},v_{i-1})$. Both had $2d^3m$ repeats per input coordinate and edge with $m$ the nearest integer to $64k^2/d^3$. Two other controls spent exactly the same tokens on $3mk$ additional repeats per quartet. The final sign test again used 101 lap probes. The two six-token methods used common Gaussian noise and had one more adaptive batch than the extra-quartet methods.

\begin{center}\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$k$ & Tokens & Both neighbors & One neighbor & More quartets & Quartet gradient\\
\midrule
7  & 2,924,807  & \textbf{.01093} & .03258 & .02214 & .02214\\
9  & 8,883,761  & \textbf{.00860} & .02572 & .02362 & .03324\\
13 & 41,514,713 & \textbf{.00872} & .02167 & .03144 & .04108\\
\bottomrule
\end{tabular}

\smallskip
\parbox{.96\linewidth}{\footnotesize\color{graytext}Mean per-teacher RMSE on held-out $3k$ words. Extra quartets are used with the raw-slice fit or the four-start gradient fit with order correction. The less expensive pilot alone gave $.08334$, $.07702$ and $.07148$ respectively.}
\end{center}

Both neighbors gave lower $3k$ error than each equal-token control on every teacher. At $k=13$ the mean paired reduction against extra quartets with raw slices was $.02271$ with Monte Carlo standard error $.00137$. The follow-up design was chosen after the pilot study. This test assumes the cycle family, successful order recovery in these trials and independent measurement noise. It cannot establish a benefit for natural language or arbitrary hidden graphs.

The accompanying code uses master seeds 801971 and 801972 for the two experiments. Separate tests check noiseless quartet formulas, gradients, tensor errors, the cancellation in \eqref{b:six} and the entropy identity. In 20 path cases up to 466 steps, including repeated mixing between adjacent edges, the largest absolute discrepancy in \eqref{b:entropy} was below $2.6\times10^{-13}$. These are numerical checks of proof ingredients. We have not implemented the full feedback codebook at the theoretical rates.

\section{Global adaptive cost}\label{sec:adaptive}
\begin{theorem}[Unrestricted interaction]
For all sufficiently large odd $k$ and $d\ge k$, the minimax token budget for \eqref{b:goal} satisfies
\[
 B_{\rm adaptive}\asymp d^2\big(k^2+\log(d/k)\big).
\]
\end{theorem}
The first term is the refinement cost in Theorem~\ref{b:local}. The other term is the price of finding even one input with substantial projection onto the span. To attain both rates, amplify a few random projections, isolate a single line with a noisy power iteration and follow the graph by subtracting consecutive local projectors. This avoids accumulating errors in a growing set of visited lines.

\subsection{Lower bound on finding even one direction}

Draw a Haar frame, put \(P=UU^\top\), and define \(F_x=\|Px\|^2\). For a coordinate plane \(a<b\), write \(D_{ab}\) for differentiation under left multiplication by the corresponding rotation. Use the Euclidean norm of this list of derivatives, denoted by \(\nabla\). For a fixed \(x\),
\[
 \sum_{a<b}D_{ab}^2 F_x=2k\|x\|^2-2dF_x,
 \qquad \|\nabla F_x\|^2=4F_x(\|x\|^2-F_x).
\]
To verify, rotate \(x\) instead of the frame. The first derivative components are signed twice the minors of \([x,Px]\). For the second identity concerning derivatives of order two, the sum of the outer products of the velocity vectors is \(\|x\|^2 I-xx^\top\) and the accelerations sum to \(-(d-1)x\). These identities also hold for zero input.

Let \(I\) be the expected squared norm of the rotation score of a transcript likelihood, with any independent seed included. For a transcript-measurable unit-ball choice \(x\), set \(a=\mathbb E F_x\). Haar integration by parts with the transcript held fixed, then Cauchy--Schwarz, gives
\[
         da\le k+\sqrt{aI},\qquad
         a\le 2k/d + I/d^2 .
\]
The score does not differentiate the algorithm's decisions. With a fixed token cap, pad stopped transcripts and expose Gaussian answers only at word ends. The likelihood for fixed observed values is a finite product with fixed queries, with bounded signals and derivatives on a compact parameter space. Independent dummy Gaussians add no information. This justifies integration and the zero conditional means of scores even for discontinuous schedules.

We claim for any fixed word of length \(l\)
\[
      \|\nabla f_U(X)\|^2\le C\sum_{j=1}^l F_{x^j}. \tag{G1}
\]
For unit coefficient vectors in rotation space the skew generator has Frobenius norm \(\sqrt2\), so the induced frame velocity has norm at most \(\sqrt2\). If \(S=\sum F_{x^j}\ge l/8\), the derivative bound of Section~\ref{b:refine} gives (G1). For \(S<l/8\), write \(a_j=\sqrt{F_{x^j}}\). Each matrix has operator norm at most \(a_j\) by homogeneity of the cycle contraction on the projected input, and Frobenius norm at most \(\sqrt 2 a_j\). The differentiated factor has bounded Frobenius norm. Use it and one other factor in the trace inequality and operator norms elsewhere. For \(l\ge2\) the absolute directional derivative is at most
\[
 C\sum_{i=1}^l\prod_{j\ne i}a_j\le Cl(S/(l-1))^{(l-1)/2}.
\]
Its square is \(O(S)\), since \(S/(l-1)\le1/4\). Length one has zero trace.

Let \(I_t\) count the expected score norm squared of answers received through token \(t\). A word's fresh Gaussian answer contributes its conditional squared gradient, and score increments are orthogonal in expectation. By (G1) charge the contribution across that word's tokens. Token \(j\) is known from the seed and observations through \(j-1\), including whether it is padding. Summing over completed words and extending by nonnegative charges to any unfinished word gives
\[
 I_t\le C\sum_{j=1}^t(2k/d+I_{j-1}/d^2),\qquad
 I_B\le 2kd\big[(1+C/d^2)^B-1\big].
\]
Thus any terminal choice has \(\mathbb EF_x\le(2k/d)\exp(CB/d^2)\).

Take a fixed finite net of lap words fine enough that one has true value at least .499 for every frame, possible by compactness and the exact lap value .5. On uniform success the net maximizer of the predictor has true value at least .099. The trace bound using two Frobenius slots gives \(|f|\le\prod_j a_j\le a_1\). Its first input therefore has expected squared projection at least \(.99(.099)^2\). This proves \(B\ge c d^2[\log(d/k)-C']\), which together with the local lower bound gives the claimed order.

\subsection{Available noisy matrix products}

Length two gives \(y^\top Px\). Section~\ref{b:pilot} gives
\[
  Q_x(y)=2f(x,x,y,y)-f(x,y,x,y)=y^\top B(x)y,
  \quad B(x)=\sum_i u_i u_i^\top\sum_{j\in N[i]}(u_j^\top x)^2.
\]
In particular \(0\preceq B(x)\preceq I\). The difference of \(Q_x((e_a+v)/2)\) and \(Q_x((e_a-v)/2)\) equals \((B(x)v)_a\) for every unit-ball \(v\). With \(n\) repeats per elementary query, a full product costs \(16dn\) tokens and adds isotropic Gaussian noise of variance \(10/n\) per coordinate. A projector product costs \(2dn\) with variance \(1/n\). Always use fresh Gaussian observations. A matrix of a fixed number of columns can be queried by dividing by its Frobenius norm, then multiplying the estimates by that norm. Skip zero inputs if needed or use an arbitrary default.

\subsection{A constant number of random seeds in the unknown span}

One seed costs \(O(d^2\log(2d))\). Start uniformly on the ambient unit sphere. Repeat the update \(w\gets\operatorname{unit}(Pw+\xi)\) for \(\lceil 2\log_2(2d)\rceil\) rounds using \(n=\lceil Cd\rceil\). The initial overlap \(a=\|Pw\|\) is at least \(c\sqrt{k/d}\) with probability \(1-O(e^{-ck})\) by Gaussian concentration. Require \(\|\xi\|\le.05\) and the component of \(\xi\) along the current normalized projection to be at least \(-a/4\). Conditionally the failure probability is at most \(C(e^{-cd}+e^{-cd a^2})\). On success the next overlap is at least \(.75a/(a+.05)\), at least \(2a\) while \(a\le.25\) and above .25 thereafter. Summing failures costs \(O(\log(2d)e^{-c'd}+\sum_{t\ge0}e^{-c' k4^t})=o(1)\), uniformly in \(d\ge k\). For a fixed teacher, rotational invariance within the span makes \(U^\top w/a\) uniform on the unit sphere in \(\mathbb R^k\), independent of \(a\). Independent seeds have independent directions. We use two for the first line and a separate bank of 60 for all neighboring triples.

\subsection{Isolating a single line with no extra logarithmic cost}

Fix any small absolute target accuracy \(\epsilon_0>0\), for example \(10^{-8}\). Put \(L=\log k\), take the first seed \(x\), and let \(\lambda_*\) be the largest eigenvalue of \(B(x)\). With probability at least .9998 for all sufficiently large \(k\), the normalized matrix \(A=B(x)/\lambda_*\) satisfies
\[
 cL/k\le\lambda_*\le CL/k,\quad
 \lambda_1(A)=1,\quad \lambda_2(A)\le 1-\eta/L,\quad
 \operatorname{tr} A^2\le C k/L^2. \tag{G2}
\]
Here \(\eta>0\) can be a very small absolute constant. To check (G2), represent the squared projected coordinates by \(a^2 Z_i/\sum Z_j\) for independent \(Z_i\sim\chi^2_1\) and write \(H_i=\sum_{j\in N[i]}Z_j\). Each \(H_i\) has law \(\chi^2_3\). At \(u=2L+\log L-D\) with a large fixed \(D\), the tail probability is comparable to \(e^{D/2}/k\) by integrating its density \(c\sqrt{t}e^{-t/2}\). There are \(\lfloor k/3\rfloor\) disjoint triples, so the maximum exceeds \(u\) except with arbitrarily small constant probability. A union bound gives \(\max H_i\le CL\) with high probability, and \(\sum H_i^2\le Ck\) with arbitrarily high constant probability by Markov. For disjoint triples the probability that \(H_i\ge u\) and \(|H_i-H_j|\le\delta\) is \(O(\delta e^D/k^2)\) for \(0<\delta<1\). For overlapping distinct triples, condition on the entire first triple. The remaining independent part of the other is \(\chi^2_1\) or \(\chi^2_2\) with interval probability \(O(\sqrt\delta)\) at length \(2\delta\). Each index has at most four such neighbors. Choose \(D\), then \(\delta\) sufficiently small, and use concentration of \(\sum Z_j\). This proves (G2) without assuming that the winning window contains the largest individual coordinate.

Start at the independent second seed \(v_0\). Apply normalized noisy products with \emph{the same} \(B(x)\) for \(T=\lceil C_1 L^2\rceil\) steps using \(n=\lceil C_2 d k^2/L^2\rceil\) per elementary query. This costs \(O(d^2 k^2)\). No eigenvalue is needed by the learner. Conditional on \(x\) satisfying (G2), the directions are those of
\[
 y_0=v_0,\qquad y_{t+1}=Ay_t+\|y_t\|\xi_{t+1},\qquad
 \xi_{t+1}\sim N(0,\sigma^2 I/d)
\]
with independent noises and \(\sigma^2=10d/(n\lambda_*^2)\) arbitrarily small by the choice of \(C_2\). A spectral-gap-only deterministic perturbation bound would lose the desired rate.

Let \(u_*\) be the leading unit eigenvector, \(P_*=u_*u_*^\top\), and
\[
 q_t=\mathbb E\|y_t\|^2,\quad b_t=\mathbb E\|(I-P_*)y_t\|^2,
 \quad m_j=d^{-1}\operatorname{tr}[(I-P_*)A^{2j}],\quad
 h_t=\mathbb E\|(I-P_*)A^t v_0\|^2.
\]
These expectations condition only on \(x,U\). Orthogonality of noise increments gives
\[
 q_t-b_t=\mathbb E|u_*^\top v_0|^2+\frac{\sigma^2}{d}\sum_{s<t}q_s,
 \qquad b_t=h_t+\sigma^2\sum_{s<t}m_{t-1-s}q_s. \tag{G3}
\]
For \(z=\exp(\eta/(2L))\),
\[
 \sum_{j\ge0} z^j m_j\le 1+C L\operatorname{tr}(A^2)/d=O(1),\qquad
 \sum_{t\ge0} z^t h_t\le1+C L\operatorname{tr}(A^2)/k=O(1).
\]
Indeed the nonleading geometric denominators are at least \(c/L\), and for positive powers the independent initialization has second moments at most \(1/k\) on each true line. The factors at time zero account for ambient directions.

Summing (G3) through \(T\) bounds \(\sum q_t\) by \(O(1)+(T+1)/k+\sigma^2[O(1)+(T+1)/d]\sum q_t\), hence by an absolute constant for sufficiently small \(\sigma\) and large \(k\). Thus \(q_t-b_t\le C/k\) and the leading coordinate changes from initialization by mean square at most \(C\sigma^2/d\). Also
\[
 b_t\le h_t+\sigma^2\sum_{s<t}m_{t-1-s}b_s+C\sigma^2/k.
\]
The recursion implies \(b_t\le C'(z^{-t}+\sigma^2/k)\). Indeed substitute this bound inductively and choose \(\sigma^2 z\sum z^j m_j<1/2\), then \(C'\) large enough to dominate the inhomogeneous terms. Choose \(C_1\) such that \(z^{-T}\le k^{-2}\). With probability at least .9998, \(|u_*^\top v_0|\ge c_0/\sqrt k\) by the seed construction and the density of one spherical coordinate. By Markov's inequality on the leading change and final orthogonal norm, choosing \(C_2\) sufficiently large makes the normalized final vector within \(\epsilon_0\) of the leading line up to sign except with an additional .0005 probability. Thresholds can be tightened for any fixed confidence. The witness remains computable with a fixed budget regardless of the observed history.

\subsection{Local triples with uniform accuracy and no drift}

Let \(P_i\) project onto the span of \(u_{i-1},u_i,u_{i+1}\). Given a unit vector \(v\) within .005 of the line \(u_i\), \(B(v)\) has eigenvalues on this triple in \([1-.005^2,1]\) and outside it in \([0,.005^2]\). The invariant subspace is \emph{exactly} this triple regardless of errors in \(v\). We can estimate \(P_i\) to operator error \(\epsilon_0\) in \(O(d^2 k^{2/3}\log k)\) tokens with the following common bank, even under adaptive reuse.

Write \(W\) for the 60 independent seed columns. With probability \(1-o(1)\), for every triple at once,
\[
  \|P_i W\|_F\le k^{-.45},\qquad
  \sigma_3(P_iW)\ge k^{-.6}. \tag{G4}
\]
The first bound follows from spherical tails and a union bound. For the second, take a net of each three-dimensional unit sphere at radius \(k^{-.6}/(2\sqrt{60})\), of size \(O(k^{1.8})\). Since \(\|W\|\le\sqrt{60}\), failure implies every projection of the bank onto some net point has magnitude at most \(2k^{-.6}\). Conditional on the 60 projection norms all exceeding .25, the probability at a fixed point is at most \((Ck^{-.1})^{60}\). Union over the nets and triples proves (G4).

Start \(Y_0=W\) each time. For \(T_0=\lceil\log k\rceil\) steps measure
\[
 Y_{t+1}=B(v)Y_t+\|Y_t\|_F E_{t+1}
\]
using fresh independent coordinate noises of variance \(10/\lceil d k^{2/3}\rceil\) in \(E\). Gaussian tails give \(\|E\|_F\le k^{-.3}\) and \(\|P_i E\|_F\le k^{-.8}\) for all steps, all estimated triples and even all true triple choices, except with probability \(o(1)\). Indeed the typical norms are \(O(k^{-1/3})\) and \(O(k^{-5/6})\), respectively, and the failure tails are smaller than any inverse power. The noises are independent of the past, and (G4) already holds uniformly before the walk.

Now \(\|Y_t\|_F\le\sqrt{60}(1+k^{-.3})^{T_0}=O(1)\). The within-triple difference from \(B(v)^tP_iW\) is \(O(k^{-.8}\log k)\) in Frobenius norm, so \(\|P_iY_t\|_F=O(k^{-.45})\). At the last step its third singular value is at least
\[
 (1-.005^2)^{T_0} k^{-.6}-O(k^{-.8}\log k)\ge k^{-.61}
\]
for large enough \(k\). The off-triple norm satisfies \(r_{t+1}\le(.005^2+k^{-.3})r_t+O(k^{-.75})\). Thus \(r_{T_0}=O(k^{-.75})\). Taking the first three left singular vectors gives a projector within \(O(k^{-.14})\) of \(P_i\), eventually below \(\epsilon_0\). In fact the third singular value of \(Y_{T_0}\) is at least that of its projection, so projecting each of those three left vectors off the true triple costs at most \(r_{T_0}/k^{-.61}\). This also proves the stated projector bound since both ranks are three.

To start the walk call the first recovered line 0. Compute \(\widehat P_0\). The leading two-dimensional space of \(\widehat P_0-v_0' v_0'^\top\), for \(v_0'\) the recovered first line representative, has projector \(R\) within \(10\epsilon_0\) of the true neighbor projector \(R_*\) by the unit eigenvalue gap. Take a fixed .05-net of its unit circle. For each net vector \(x\), measure the two-by-two compression of \(B(x)\) to this space by polarization to operator error \(\epsilon_0\) with failure at most .0005 over the whole net, at constant cost. Choose the vector producing the largest measured gap and keep its top eigenvector as line 1. To see why this succeeds, extend each compression by zeros. It differs from \(R_* B(x) R_*\) by at most \(21\epsilon_0\). The latter is diagonal along the two actual neighbors. Some net vector is within .051 of one true neighbor. Its corresponding eigenvalue exceeds .99 while the other is below .01, because the two neighbors are nonadjacent for \(k\ge5\). The winning measured gap therefore exceeds .95. Weyl's inequality (or the variational characterization) and projection of its eigenvector equation onto the complement of the true winner give line error below .005. For a measured matrix with negative second eigenvalue, its full-space second eigenvalue is zero, changing the gap by at most the measurement error. Either neighbor fixes a valid orientation.

At step \(i\ge1\), compute \(\widehat P_i\) and take the largest eigenvector of \(\widehat P_i-\widehat P_{i-1}\) as line \(i+1\). The exact difference is \(u_{i+1}u_{i+1}^\top-u_{i-2}u_{i-2}^\top\), with top gap one. Each new line has error \(O(\epsilon_0)<.005\) from two accurate projectors, independent of earlier line errors within tolerance. Stop at \(k\) lines. This walk costs \(O(d^2 k^{5/3}\log k)=O(d^2 k^2)\). It does not project against a growing set of estimated lines.

Apply Section~\ref{b:refine}'s six-token refinement, nearest-frame projection and sign test. Their failure probabilities can be reduced below .004 by increasing constants and the pilot above kept below .005. Costs including all seeds are \(O(d^2[k^2+\log(2d)])\), equivalent to the claimed order. All asymptotic thresholds can be large. This asymptotic law allows arbitrarily many messages.

\section{Feedback beyond polynomial budgets}\label{sec:high}
For a fixed schedule its total squared odd response controls the sign test. A high moment of this entire sum allows many schedules. Bounding separate detection events would pay for the number of words twice.

\begin{theorem}[Exponential range]\label{thm:high}
Put $t=(B/k)^{1/k}$. There are absolute $c,C>0$ such that for all sufficiently large odd $k$,
\[
 B\ge Ckd^5t\log(2k),\quad 1<t\le cd
 \quad\Longrightarrow\quad
 \log A_*(B)\asymp kd\log\frac{t}{t-1}.
\]
For $1<t\le 2$ the more precise expression is
$\frac p2\log(k/\log B)+O(p)$.
In particular, if $\log B/k\to\alpha\in(0,\infty)$ and $\log d=o(k)$, the order is $kd\log(1/(1-e^{-\alpha}))$. The constants in the order comparison can be chosen uniformly. We do not determine the multiplicative constant for fixed positive $\alpha$, or the transition to zero feedback for $t$ comparable to $d$.
\end{theorem}

\begin{proof}
For any positive integer $q\le d$ and any odd word, we claim
\begin{equation}\label{eq:mom}
                 \big\||f_U(X)|^2\big\|_{L^q(U)}
                   \le (C_1 q/d)^k .
\end{equation}
Use the discovery bins of Section~\ref{b:moment}. Conditional on the previously discovered columns, the $L^q$ norm of the squared projection of a vector onto the next column is at most $2q/(d-j+1)$ times its squared residual norm, by the same spherical moments. Minkowski within $F$ gives $\|a_F\|_q\le 4q/(d-j+1)$. Conditional Minkowski on $m_j$ in $L^{2q}$ thus gives a multiplier $46\sqrt{q/(d-j+1)}$ on $m_{j-1}$. The upper envelope at the last stage uses only the first $k-1$ columns. Sum over the same orders to obtain $C_2^k(q/d)^{k-1}$. This suffices when $d/q\le k^2$.

Otherwise, for length below $2k$ retain one slot per edge on each walk and use the conditional $2q$-moments on all $k$ edges. There are at most $k2^{2k}$ walks. For length at least $2k$, apply H\"older to the first $2k$ norms with moment $4kq$. The result for the left side of \eqref{eq:mom} is at most
$(k/2)^2 k^{1/q}(16kq/d)^{2k}$. Since $k^2q/d<1$, this also suffices.

With coins fixed, write $H_s$ for the sum of squared odd means over schedule $s$. There are at most $B/k$ nonzero terms. Conditional on the reference frame and seed, the sequential divergence against one flipped column is at most $2\max_s H_s$. Averaging, the same testing argument as before yields
\[
 .98^2\le \E\max_s H_s\le A^{1/q}(C_1 tq/d)^k .
\]
Take $q=\lfloor d/(4C_1t)\rfloor$, reducing $c$ to ensure $q\ge d/(8C_1t)$. This gives $\log A\gtrsim kd/t$. For $t\le 2$, the list and ball proof still gives $\frac p2\log(k/\log B)-O(p)$, since $k\log B=O(k^2)=O(p)$. The net proof works with $\eps=c_0\sqrt{\log B/k}$ for sufficiently small absolute $c_0$ since the nonidentity contribution is then exponentially smaller than $B^{-1/10}$. Together these give both estimates near one, using $\log B/k=\log t+(\log k)/k\asymp t-1$ there under the pilot assumption.

For $2\le t\le64$ a sufficiently fine constant operator net as in Section~\ref{b:coding} costs $O(kd)$ in log size. For instance use radius $.05$, giving diagonal product at least $.99^k$ on pilot success and other terms at most $2k(.06)^{k-1}$. A constant times $.99^{-2k}$ repetitions suffices.

For larger $t$ let $a=2/\sqrt t$. Spend at most half the budget on the fixed pilot to frame error $a/100$ in Frobenius norm, using Proposition~\ref{b:pilotclaim} and nearest-frame projection. This is where the extra factor $t$ in the sufficient pilot condition enters. Use a public list of independent words, each with $k$ independent uniform sphere columns $w_i$. Send the first index with $\langle w_i,v_i\rangle\in[a,2a]$ for all $i$, or a default. The density $c_d(1-z^2)^{(d-3)/2}$ with $c_d\asymp\sqrt d$ shows single-column probability at least $\exp(-C_3 d a^2)$ by integrating over this interval, since $2a\le1/2$ and $da^2\ge1$. A list of $\lceil 10\exp(C_3kda^2)\rceil$ words misses with probability below $.001$.

Condition on success, the pilot, and the teacher oriented toward it. The accepted columns are independent truncated sphere samples. Diagonal factors are at least $.99a$. For a moved coordinate $j\ne i$, decomposition along $v_i$ and its orthogonal complement gives
$\E|\langle w_i,u'_j\rangle|\le 2a^2/100+1/\sqrt{d-1}\le .1a$
for small enough $c$. A fixed coordinate costs at most $2.01a$. By independence and Markov, the probability that the sum of absolute nonidentity products exceeds $(.99a)^k/2$ is bounded by $4k(2.01)(.1)^{k-1}/(.99)^k=o(1)$. Thus the aligned mean exceeds $(.99a)^k/4$ with the remaining probability. A constant times $(.99a)^{-2k}$ repetitions costs $o(B)$ tokens. Use the unquantized frame for prediction after sign correction. The combined failure can be made below $.01$, and log list size is $O(kd/t)$.
\end{proof}

The public list may be enormous. It prices the information needed to choose a lap. In particular, at $d=k$ and $B=k\exp(\alpha k)$ for fixed $\alpha>0$, the required log size has order $k^2$. A rule that vanishes simply because $d/k=1$ misses this regime.

\subsection{A rankable description in the fine regime}
In the coordinates of Section~\ref{b:coding} use the free entries of $T$ and the upper triangle of $S$. With $p$ entries in total their Euclidean norm is at most
$L=\pi\sqrt{k/2+\min(d-k,k)/4}$. Round each entry independently and without bias to an adjacent multiple of $h=c_1\eps/\sqrt d$. Each unit bilinear form of the $T$ error has a subgaussian tail $2\exp(-c_2 u^2/h^2)$ at $u$. The same holds for $S$ since $\sum_{i<j}(x_i y_j-x_j y_i)^2\le1$. Taking quarter nets of both spheres of size at most $9^d$ each, and bounding the operator norm by twice the largest net test, gives both errors below $\eps/2$ with positive probability for small $c_1$. One can check candidates until one passes, or enumerate all adjacent choices to avoid any failure. This is an existence and encoding argument in exact arithmetic.

Every such integer vector has squared norm at most $M=\lceil(L/h+\sqrt p)^2\rceil$. The disjoint unit cubes fit inside radius $\sqrt M+\sqrt p/2$, hence their count is at most $(C/\eps)^p$ by the ball volume formula for $0<\eps<1$. Rank integer vectors recursively by their first coordinate, using
\[
 N(0,M)=1,\qquad N(j,M)=\sum_{z^2\le M}N(j-1,M-z^2).
\]
The rank and reflection bit give a literal fixed-length message of $1+\lceil\log_2 N(p,M)\rceil$ bits. The table has $O(pM)$ entries with $O(\sqrt M)$ additions each. This improves on sending fixed-width scalars in a box. Selecting a valid rounded point by exhaustive search can still be exponential.

\section{What blind measurements reveal about the graph}
\begin{proposition}[Leaf ambiguity and cycle signs]
Let the unknown graph be finite, simple, connected, nonbipartite and of girth at least five, with one orthonormal direction per edge. Exact pair and quartet means determine its isomorphism class, its individual nonpendant lines, and the subspace of each set of pendant edges sharing a parent. Any orthonormal basis of such a pendant subspace gives the same traces at every length. After fixing the graph and these bases, all even means determine the remaining edge signs up to vertex switches and one simultaneous reversal. The shortest possible distinguishing odd length is the odd girth.
\end{proposition}
\begin{proof}
The contraction proof uses only triangle-freeness. A four-step closed walk has at most two distinct edges since the graph has no quadrangle. Thus \eqref{b:slices} holds with closed neighborhoods in the line graph. Pairs recover the span. Two edges give identical eigenvalue functions of $x$ precisely when their closed neighborhoods coincide, since their difference is a sum of signed coordinate squares. A generic $x$ separates all distinct functions, by avoiding finitely many proper quadratic zero sets. Equal neighborhoods require adjacency. Writing the edges as $uv,uw$, any other edge at $v$ would have to meet $uw$, creating a triangle. The same applies to $w$. Conversely sibling leaves do have equal neighborhoods. Conjugating every adjacency matrix by an orthogonal rotation on these leaf vertices rotates the corresponding coefficients and preserves traces. For example, two leaves at one vertex of a pentagon prevent even unlimited observations from identifying their individual lines.

Select any orthonormal basis in each joint eigenspace. Applying the slice at each basis vector reads the closed neighborhoods as zeros and ones on this basis. Distinct maximal cliques of size at least two in the resulting line graph are precisely the stars of nonleaf vertices, because three edges which meet pairwise must share a vertex. Reconstruct a vertex for each such star and add a fresh leaf for every missing endpoint. This is the triangle-free instance of Whitney's reconstruction principle~\cite{whitney}.

With bases fixed, sign changes act by their product along each walk. Vertex switches are simultaneous diagonal conjugations. Fix all spanning tree signs positive by switches. For a chosen root, a tree route to one chord endpoint, the chord, and the tree path back give a closed word in the edge basis whose nonzero mean has the sign of that chord. All summands have the same sign. Even such words read the corresponding signs. Concatenating two odd rooted words reads their product in an even trace. Nonbipartiteness guarantees at least one odd fundamental word. Thus exactly one bit remains, since global negation preserves all even traces and reverses every odd trace. An odd closed walk contains an odd cycle, and a shortest odd lap has nonzero mean. Two odd cycles joined by a bridge illustrate why one must allow repeated edges in the even test.

For each nonpendant target, choose one other edge at each endpoint. These flanks are disjoint, with the target the only edge joining their endpoint sets. The six-slot cancellation proof still works. A single replacement leaves a doubled flank, so at most four edges have odd multiplicity. Such edges would have to form an even-degree subgraph, impossible at girth at least five unless there are none. The projector and disjointness arguments in Section~\ref{b:refine} then apply unchanged. Pendant edges need not have two flanks.
\end{proof}
This is an identifiability statement with exact means. Neither the pilot complexity nor the communication lower bound for a single cycle follows for arbitrary graphs. In a model with separately labeled input blocks for each edge, the laboratory already knows where to aim a single-edge experiment. The blind frame model studied here supplies no such labels.

\section{Finite messages for a noisy pilot}
We drew 64 new teachers for each $k=7,9,13$, with $d=k+2$, using the raw symmetrized, ordered and gradient-refined pilot above. We used $8k^2$ repetitions per ordered coordinate pair and $\lceil k^2/2\rceil$ per quartet. All 192 pilots recovered the cyclic order. Each message chose one word repeated 101 times. To orient the unrounded pilot, multiply the measured mean by the sign predicted for this word by the pilot itself, breaking a zero prediction toward positive. A fixed coordinate lap and an unrounded message bracket the comparison.

We ranked rounded block coordinates with the integer-ball recursion above. For each squared radius $M$ the experimental step was $L/\sqrt M$. We rounded to nearest, decrementing nonzero magnitudes by least increase in squared error until feasible. This heuristic need not satisfy the operator guarantee. The control spends the same bits on the largest fitting integer ball in $dk$ coordinates using norm bound $\sqrt k$, followed by a nearest-frame projection. Both decoders receive literal bitstrings. They share teachers, observations and terminal Gaussian noise. Conditional error integrates out only that last noise, with the correct sign defined by the best orientation of the unrounded pilot.
\begin{center}
\includegraphics[width=.99\linewidth]{study/rate.pdf}\\
\parbox{.95\linewidth}{\small\textbf{Which word should the laboratory play?} Mean probability of a correct sign, with $1.96$ standard errors across teachers. The dashed reference is chance. The large-$k$ expansion in Theorem~\ref{b:main} is outside its range here since $\log B>k$.}
\end{center}
At $k=13$ and 258 bits the mean error was $.26975$ (SE $.00653$) for block coordinates versus $.06645$ ($.00436$) for direct coordinates. At 415 bits it fell to $.000210$ versus $.000362$. The fixed lap gave $.50000$ and the unrounded pilot $.000003$. Even with the latter, mean relative tensor error was $.434$. Sign accuracy cannot substitute for the simultaneous prediction criterion. In a separate check of the global pilot, only 17 of 24 trials at $(k,d)=(13,13)$ reached the coarse tolerance at the larger tested power budget, and none at the smaller one. The proof allows very large constants.

\section{Related work and open problems}

\smallhead{Observability.}
Cyclic traces are classical in tensor rings \cite{ring}. Spectral recovery of weighted automata and recurrent predictors \cite{wrnn} and of finitely correlated states \cite{fcs} explains how short statistics can reveal a latent realization under suitable rank and conditioning assumptions. Here every even observation is invariant under a sign flip that changes the answer at the target length. The short measurements are useful because they select a later experiment. Tensor network recovery \cite{recover} includes unknown ordering of physical modes. Our unknown order is the incidence order of hidden directions within the same input space.

\smallhead{Estimating the frame.}
Fourth moments in independent component analysis \cite{ica}, randomized joint diagonalization \cite{joint} and optimization of polynomial rewards \cite{opt} give precedents for several algorithmic ingredients. Our model-specific operations are the subtraction of ordered traces in \eqref{b:slices}, the ordering test from overlapping neighborhoods and cancellation of all single-slot errors in \eqref{b:six}. The experiments do not favor a unique optimization method.

\smallhead{Describing an experiment.}
The schedule restriction is related to the output-range definition of Dwork et al.\ \cite{dwork}. The covering exponent of a space of orthonormal frames and principal-angle coordinates have established foundations \cite{entropy,grass}. The entropy calculation uses the chain rule for a Markov path, a special case of exact tree factorizations \cite{wain}. The extra step needed here is the implication from one detectable odd response to a finite list of nearby frames, uniformly in the allowed training length. Merely counting the dimension of the frame would not justify that implication.

\smallhead{What remains open.}
Theorem~\ref{thm:high} leaves open the exact leading constant at fixed positive $\alpha$, the last transition to a fixed schedule, and budgets below the fixed pilot. Theorem~\ref{b:local} and the global pilot have large hidden constants. Can a procedure attain both short feedback and the adaptive token rate? For general graphs a statistical treatment should target the identifiable leaf subspaces and account for the sizes of the cycles used in the sign tests.
\smallhead{Context.}
The power method with noisy products has a large literature~\cite{hardt}. Here the relevant noise budget follows from the trace of powers outside the leading direction. Quantizing subspaces for limited feedback is classical~\cite{dai}. Here the sign of a sequence product, rather than a chordal distortion, determines which command is useful.

\end{document}